\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.12in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\definecolor{ink}{HTML}{183348}
\definecolor{sea}{HTML}{006461}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={A free Q/Z-action on a closed five-manifold without circle symmetry},
 pdfauthor={Arun Rajagopalan}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}
\newcommand{\D}{\Q/\Z}
\DeclareMathOperator{\Out}{Out}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\begin{document}
\thispagestyle{first}
\begin{center}
{\LARGE\bfseries\color{ink} A free $\D$-action on a closed five-manifold\\[4pt]
without circle symmetry\par}
\medskip
{\large Arun Rajagopalan}\quad\href{https://orcid.org/0000-0001-7245-0420}{\small ORCID 0000-0001-7245-0420}
\par\smallskip{\small Correspondence: \href{mailto:arun.rajagopalan@vidailabs.co.in}{\texttt{arun.rajagopalan@vidailabs.co.in}}}
\end{center}
\begin{abstract}
We construct a closed smooth five-manifold on which the discrete group
$\D$ acts freely by diffeomorphisms, although the manifold admits no
effective continuous circle action. We move a gluing disk around a
framed loop in a family of connected sums. Compatible roots of the loop
give a tower of cyclic coverings whose deck transformations agree on
the original manifold. A degree-one map to the five-torus and the
trivial center of the fundamental group exclude circle actions. The
resulting action is faithful on the fundamental group up to inner
automorphisms and trivial on integral cohomology.
\end{abstract}

\section{The question and the result}
The cyclic subgroups of the circle fit together. For example, rotation
by a sixth of a turn squares to rotation by a third of a turn and cubes
to a half-turn. If a manifold admits free cyclic actions of every order,
there is no such compatibility built into the hypothesis. Even if the
actions do fit together in this way, must the manifold admit an effective
circle action? The following construction gives a negative answer.

\begin{thm}\label{main}
There is a closed, connected, oriented smooth five-manifold $M$ with a
free action of the discrete group $\D$ by diffeomorphisms and no
effective continuous $S^1$-action. The homomorphism
$\D\to\Out(\pi_1 M)$ is injective, while the action on $H^*(M;\Z)$ is trivial.
\end{thm}

\begin{cor}\label{finite}
On the same $M$, every finite cyclic group acts freely and smoothly.
\end{cor}
\begin{proof}
Restrict the action to $(\frac1n\Z)/\Z$ for each $n\geq 1$.
\end{proof}

\paragraph{Origin and earlier announcement.}
I thank \texttt{@nihilunbounded} for asking on 10 December 2026 for
the finite cyclic conclusion together with the exclusion of effective
circle actions, even those with stabilizers \cite{TopologyProblem2026}.
On the same day R.~Narkaj (\texttt{@NarkajR}) posted an image announcing
a closed connected oriented smooth five-manifold with a free discrete
$\D$-action and no effective continuous circle action \cite{Narkaj2026}.
The image gives the statement without a construction. I make no claim of priority. I posted the
finite cyclic argument on 13 December in India (12 December UTC)
\cite{RajagopalanReply2026}. I first learned of Narkaj's announcement
on 24 December 2026, after the original proof and the compatible-action
addendum dated 13 December had been written.

\paragraph{Conventions.}
We identify $\D$ with the torsion subgroup of $\R/\Z$, but give it the
discrete topology. Freeness means that each nonidentity element moves
every point. We impose no proper discontinuity condition. For the
circle itself we use its ordinary topology, and effectiveness means
that only the identity acts trivially on the whole manifold.

\newpage
\section{Related work and strategy}
\paragraph{From finite cyclic groups to the rational circle.}
Weinberger \cite[p.~450]{W87} proved that a closed simply connected
manifold of even dimension admitting free cyclic actions of every order
also admits a free $\D$-action. His theorem does not prescribe its
restrictions. Our manifold has odd dimension and nontrivial fundamental
group. Manevitz and Weinberger \cite{MW96} obtained an effective
$\D$-action from effective cyclic actions with a common Lipschitz bound.
Imamura \cite{I22} extended the argument to direct systems of torsion
groups. Separate smooth actions on a compact manifold need not come
with a common Lipschitz bound.

Manevitz and Weinberger \cite[p.~153, item (2) and the following remark]{MW96}
also describe a free $\D$-action on a product with $\R^3$ and give an
obstruction to fixed-point-free circle actions. They explicitly
anticipate a compact example. Theorem~\ref{main} gives a compact example
in which even circle actions with fixed points are excluded if effective.

\paragraph{Large cyclic actions without circle symmetry.}
Positive discrete degree of symmetry in the sense of Mundet i Riera
\cite{M26} requires effective cyclic actions of unbounded order.
Cappell, Weinberger and Yan \cite[Section 2]{CWY13} constructed closed
aspherical manifolds with nontrivial fundamental group center and no
nontrivial circle action. Van Limbeek \cite[Remark 1.3]{vL17} records
Weinberger's observation about a degree-three self-cover. Mundet i Riera
\cite[Theorem 1.11 and Section 13]{M26} proves the existence of regular
self-covers of every odd degree for these examples. Pullback from the
circle gives cyclic deck groups, hence free cyclic actions. See also
\cite[Theorem 3.7]{M24}. This argument leaves the even orders open.

\paragraph{Strategy.}
Write $S^1=\R/\Z$ and $\T^j=\R^j/\Z^j$. We will construct bundles over
$S^1$ with fiber $X\#\T^4$. A loop of frames in $X$ specifies the
motion of the gluing disk. Its projection to $X$ must have infinite
order in $\pi_1 X$ to force the center calculation below. At the same
time the framed loop must have roots of all factorial orders, compatible
from one level to the next. Squaring the lifts of rational elements
achieves both requirements.

The quotient manifolds may vary with the order. All finite initial
segments of the resulting tower give iterated free actions in the
terminology of Daura Serrano \cite[Definition 1.12]{Daura25}.
To obtain compatible actions on $M$ itself, we identify each composite
cover as a pullback from the circle. This also fixes the choice of
generators. Finally, a collapse onto $\T^5$ puts $M$ within the scope of
the classical obstruction to circle actions on hypertoral manifolds.

\section{Framed loops and connected sums}
\subsection{Compatible roots}
Choose a finitely presented group $G$ containing the additive group
$\Q$. Existence follows from Higman \cite{Higman61}, and Belk, Hyde
and Matucci \cite{BHM22} give an explicit example. Put $A=G*\Z$.
Both factors are nontrivial, so the free product normal form gives
$Z(A)=1$. Realize $A$ as the fundamental group of a closed connected
oriented smooth four-manifold $X$, for instance by the handle
construction in \cite[Theorem 1.23]{Calegari19}.

Fix a Riemannian metric on $X$ and a base frame in its oriented
orthonormal frame bundle $P$. The homotopy exact sequence gives
\[
 \pi_1(SO(4))\longrightarrow\pi_1(P)\xrightarrow{q} A\longrightarrow 1 .
\]
The kernel $K$ of $q$ has order at most two because
$\pi_1(SO(4))\cong\Z/2$. Conjugation preserves $K$ and fixes its
identity, so $K$ is central.

Write $d_k=k!$ for $k\geq1$ and let $a_k\in A$ be the image of
$1/d_k\in\Q$, using multiplicative notation in $A$. Choose arbitrary
lifts $b_k\in\pi_1(P)$ of $a_k$. Since $a_{k+1}^{k+1}=a_k$, there is
$z_k\in K$ with $b_{k+1}^{k+1}=b_kz_k$. Consequently
\begin{equation}\label{roots}
 (b_{k+1}^2)^{k+1}=(b_kz_k)^2=b_k^2 .
\end{equation}
This removes the framing ambiguity even when $k+1$ is even. Choose
smooth based loops $\lambda_k$ representing $b_k^2$. In particular the
projection of $\lambda_1$ represents $a_1^2$, of infinite order.

\subsection{The moving disk}
We use fiberwise connected sum along sections, as in
\cite[Section 7]{Konno21}. Related constructions include dragging a
summand in dimension six \cite[Chapter 10, Proposition 10.2]{Friedrich17}
and point pushing via monodromy \cite[Section 3]{PT22}. Here the
parametrization of the whole disk matters.

Let $D_r\subset\R^4$ be the closed radius-$r$ disk. Choose $2\varepsilon$
below the injectivity radius of $X$ and small enough for an oriented
chart $j:D_{2\varepsilon}\to\T^4$ extending beyond the disk. Set
$B_r=j(D_r)$ and $p=j(0)$. For a smooth loop of frames
$\mu(t)=(\gamma(t),L_t)$ define
\[
 e_\mu(v,t)=\bigl(\exp_{\gamma(t)}(L_t v),t\bigr),
 \qquad (v,t)\in D_{2\varepsilon}\times S^1.
\]
This is an embedding into $X\times S^1$. Each disk embeds, and the
second coordinate separates different parameters even when $\gamma$
crosses itself.

Remove the interiors of $e_\mu(D_\varepsilon\times S^1)$ and
$B_\varepsilon\times S^1$ from $X\times S^1$ and $\T^4\times S^1$,
respectively. Using one fixed orthogonal reflection $R$ of $\R^4$,
identify the boundaries by
\begin{equation}\label{glue}
 e_\mu(v,t)\sim (j(Rv),t),\qquad |v|=\varepsilon .
\end{equation}
Use radial collars for the smooth structure. The reflection reverses
boundary orientation, so the resulting $M(\mu)$ is closed and oriented.
The projection to $t$ is a smooth bundle with connected fiber
$X\#\T^4$. Indeed, over a small interval the moving parametrized disk
can be straightened by isotopy extension \cite[Chapter 8, Section 1]{Hirsch76}.

\begin{lem}\label{vertical}
Homotopic smooth loops of frames give bundles isomorphic over the identity
of $S^1$, by a diffeomorphism equal to the identity on the torus piece.
\end{lem}
\begin{proof}
Smooth a homotopy relative to its ends. Write $e_{s,t}(v)$ for the
$X$-coordinate of the moving disk at homotopy time $s$ and base point
$t$. On its image prescribe the time-dependent vector field
\[
 V_s(e_{s,t}(v),t)=\bigl(\chi(|v|)\partial_s e_{s,t}(v),0\bigr),
\]
where $\chi$ is smooth, equals one up to $3\varepsilon/2$, and vanishes
near $2\varepsilon$. The inverse disk coordinates vary smoothly and
the cutoff is constant near zero. Extension by zero gives a smooth
vertical field on $X\times S^1$. Compactness gives a flow for the full
interval. Uniqueness carries every point with $|v|\leq3\varepsilon/2$
along its prescribed path with $v,t$ fixed. Thus the flow respects the
parametrization throughout a collar of the seam in \eqref{glue} and
glues smoothly to the identity on the other piece.
\end{proof}

\section{One action on the original manifold}
Let $E_k=M(\lambda_k)$, write $f_k:E_k\to S^1$ for the projection,
and fix $M=E_1$. For $j\geq1$ put $p_j(t)=jt$. Pulling $E_{k+1}$
back by $p_{k+1}$ replaces the framed loop by
$\lambda_{k+1}\circ p_{k+1}$ in both the disk embedding and the
gluing. This loop represents $(b_{k+1}^2)^{k+1}$, so \eqref{roots}
and Lemma~\ref{vertical} give a bundle isomorphism
\[
 B_k=(f_k,q_k): E_k \xrightarrow{\ \cong\ }
 \{(u,z)\in S^1\times E_{k+1}:(k+1)u=f_{k+1}(z)\}.
\]
Here $q_k:E_k\to E_{k+1}$ is obtained by projection to $z$. It is a
$(k+1)$-sheeted covering with $f_{k+1}q_k=p_{k+1}f_k$.

\begin{lem}\label{composite}
Set $Q_1=\mathrm{id}_M$ and $Q_{k+1}=q_k Q_k$. For every $k$ the map
\[
 D_k=(f_1,Q_k): M\longrightarrow
 P_k=\{(t,y)\in S^1\times E_k:d_k t=f_k(y)\}
\]
is a diffeomorphism.
\end{lem}
\begin{proof}
For $k=1$ this is the graph identification. Given the assertion at
level $k$, the inverse at level $k+1$ is
\[
 (t,z)\longmapsto D_k^{-1}\bigl(t,B_k^{-1}(d_k t,z)\bigr).
\]
Indeed $(k+1)d_k t=f_{k+1}(z)$, so the inner inverse yields the unique
$y$ with $f_k(y)=d_k t$ and $q_k(y)=z$. The outer inverse then yields
the unique $x$ with $f_1(x)=t$ and $Q_k(x)=y$. Both operations are smooth.
\end{proof}

\begin{prop}\label{compatible}
There is a free action $r\mapsto T_r$ of the discrete group $\D$ on $M$
by diffeomorphisms. For each $k$, the subgroup
$C_k=(\frac{1}{d_k}\Z)/\Z$ acts as the full deck group of $Q_k$.
\end{prop}
\begin{proof}
For $r\in C_k$, transport $(t,y)\mapsto(t+r,y)$ through $D_k$.
The resulting diffeomorphism $T_r^{(k)}$ is uniquely characterized by
\begin{equation}\label{unique}
 f_1 T_r^{(k)}=f_1+r,\qquad Q_k T_r^{(k)}=Q_k .
\end{equation}
The translations act transitively and freely on each fiber of $Q_k$.
Since $M$ is connected, a deck transformation is determined by the
image of one point, so these exhaust the deck group.

For $r\in C_k\subset C_{k+1}$, compose the second identity in
\eqref{unique} with $q_k$. The two defining equations now hold at level
$k+1$, whence $T_r^{(k)}=T_r^{(k+1)}$ by uniqueness. Write $T_r$ for
this common map. Every pair of rational classes belongs to some $C_k$,
where the translations give $T_r T_s=T_{r+s}$ and $T_0=\mathrm{id}$.
For $r\ne0$ the first identity moves the base coordinate of every point.
\end{proof}

In particular $T_{1/6}^2=T_{1/3}$ and $T_{1/6}^3=T_{1/2}$ as maps
on $M$. The pullback description is essential here. Regularity of
successive covers alone would not even imply regularity of their composite.

\section{The obstruction to circle symmetry}
\subsection{The center of the fundamental group}
Let $a=a_1$. Removing either tube interior in \eqref{glue} preserves
the fundamental group of the ambient product. Indeed the core is an
embedded circle of codimension four. By relative transversality loops
and homotopies of loops can avoid it. Radial retraction then carries
the core complement onto the complement of the open tube.

The common boundary is $S^3\times S^1$. Its fundamental group generator
follows the parameter circle at a fixed sphere coordinate. Contracting
that coordinate radially in each original product gives the graph of
the projected loop representing $a^2$ on the $X$ side and a vertical
circle on the torus side. Use the radial paths at $t=0$ for change of
base point. Van Kampen's theorem now gives
\begin{equation}\label{amalgam}
 \Gamma=\pi_1 M\cong U*_{C}V,\qquad
 U=A\times\Z,\quad V=\Z^4\times\Z ,
\end{equation}
where $C\cong\Z$ has generator $(a^2,1)$ in $U$ and $(0,1)$ in $V$.
The last coordinates give injectivity, and each image is proper.

\begin{lem}\label{center}
The center of $\Gamma$ is trivial.
\end{lem}
\begin{proof}
By the normal form for amalgams \cite[Chapter I, Section 1]{Serre80},
any $z\notin U$ has a reduced expression
$u_0v_1u_1\cdots v_\ell u_\ell$, where $\ell\geq1$,
$v_i\in V\setminus C$, the interior $u_i$ lie in $U\setminus C$,
and $u_0,u_\ell\in U$. Choose $u\in U$ with
$u_\ell u u_\ell^{-1}\notin C$. In $zuz^{-1}$ the letters $v_\ell$
and $v_\ell^{-1}$ on either side of this middle syllable survive
reduction. Thus $zuz^{-1}\notin U$ and $z$ is not central.
Interchanging $U,V$ gives $Z(\Gamma)\subseteq U\cap V=C$.
A central element therefore has the form $(a^{2m},m)$ in $U$.
Commutation with $A\times\{0\}$ forces $a^{2m}\in Z(A)=1$.
Since $a$ has infinite order, $m=0$.
\end{proof}

\subsection{A degree-one map}
Define $F:M\to\T^4\times S^1$ over the base by sending the punctured
$X$ piece to $(p,t)$ at time $t$. On the torus side use the identity
outside $B_{2\varepsilon}$ and put
\[
 F(j(rw),t)=\bigl(j(2(r-\varepsilon)w),t\bigr),
 \qquad |w|=1,\quad\varepsilon\leq r\leq2\varepsilon .
\]
At the inner boundary this agrees with the constant fiber map and
at the outer boundary it agrees with the identity. Hence $F$ is
continuous. A point outside $B_{2\varepsilon}\times S^1$ has a single
preimage where $F$ is locally the orientation-preserving identity.
The local degree formula gives $\deg F=1$.

\begin{prop}\label{nocircle}
The manifold $M$ admits no effective continuous circle action.
\end{prop}
\begin{proof}
Apply Washiyama and Watabe \cite[Theorem A(2)]{WW83} with both
dimensions equal to five. The target $\T^5$ is aspherical, and $F$
induces a nonzero map on top integral cohomology. An effectively
acting compact connected Lie group must therefore be a torus of rank
at most the rank of $Z(\pi_1 M)$. Lemma~\ref{center} gives rank zero.
\end{proof}

This obstruction also follows from Donnelly and Schultz
\cite[Theorem 2.1]{DS82} or Gottlieb, Lee and {\"O}zayd{\i}n
\cite[Proposition 3.1]{GLO85}. Only the target needs to be aspherical.
We give a second proof to make explicit the treatment of fixed points.

\begin{proof}[Alternative proof of Proposition~\ref{nocircle}]
Let $\phi_t$ be an effective continuous circle action. For a loop
$\alpha$ at $x$, the square $(s,t)\mapsto\phi_t(\alpha(s))$ shows
that the orbit loop at $x$ commutes with $[\alpha]$. Consequently every
orbit loop is null-homotopic by Lemma~\ref{center}.

The half-turn $h=\phi_{1/2}$ is a nonidentity involution isotopic to
the identity. Lift $F(\phi_t x)-F(x)$ to a continuous function
$L(x,t)\in\R^5$ on $M\times[0,1]$ with $L(x,0)=0$. Null-homotopy
gives $L(x,1)=0$. Put $v(x)=L(x,1/2)$. Uniqueness of lifts gives
\[
 L(x,1/2+t)=v(x)+L(hx,t)\qquad(0\leq t\leq1/2).
\]
Hence $v(hx)=-v(x)$, so $F'(x)=F(x)+v(x)/2$ modulo $\Z^5$ is
$h$-invariant and homotopic to $F$ by scaling $v$. It has degree one.

For an effective orientation-preserving continuous action of a finite
group $H$ on a closed connected oriented $m$-manifold $Y$, the
quotient map $\pi$ satisfies
\[
 \pi^*H^m(Y/H;\Z)\subseteq |H|H^m(Y;\Z)
\]
by Mundet i Riera \cite[Lemma 4.4]{M26}, generalizing
\cite[Lemma 2.5]{DS82}. This holds with fixed points. Use the
cohomology convention of that lemma on the quotient. Since $F'$ factors
through $M/\langle h\rangle$, its pullback of the orientation class
is divisible by two, a contradiction.
\end{proof}

\section{What the action detects}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Propositions~\ref{compatible} and~\ref{nocircle} give the two existence
claims. Faithfulness in $\Out(\Gamma)$ follows on each finite subgroup
from Donnelly and Schultz \cite[Theorem 2.8(i)]{DS82}, since $M$ maps
with degree one to an aspherical manifold and has centerless fundamental
group. Here is a direct verification for our tower.

Fix $k$ and identify $\Gamma$ with its image in $\Delta=\pi_1(E_k)$
under $Q_k$, using compatible base points. Winding around the base
gives a surjection $w:\Delta\to\Z$ because the fiber is connected.
By Lemma~\ref{composite}, a loop lifts to a closed loop precisely when
its winding is divisible by $d_k$. Thus
$\Gamma=w^{-1}(d_k\Z)$. The deck group $\Delta/\Gamma$ acts on
$\Gamma$ by outer conjugation, as one sees by projecting a path from
the base point to its deck translate.

Suppose conjugation by $\delta\in\Delta$ on $\Gamma$ agrees with
conjugation by $\gamma\in\Gamma$. Then $c=\gamma^{-1}\delta$
centralizes $\Gamma$, and $c^{d_k}\in\Gamma$. Thus $c^{d_k}$ belongs
to $Z(\Gamma)=1$. It follows that $d_k w(c)=0$, hence $w(c)=0$
and $c\in\Gamma$. Therefore $\delta\in\Gamma$. Every nonzero class
lies in some $C_k$, proving injectivity.

Finally, let $L=H^i(M;\Z)$, a finitely generated abelian group. For
$m\geq2$ the induced image of $\D$ in $\operatorname{Aut}(L/mL)$
is finite, abelian and divisible, hence trivial. Indeed multiplication
by its order is both zero and surjective. Consequently
$T_r^*\alpha-\alpha\in mL$ for every $m$. The intersection of these
subgroups is zero by the structure theorem for finitely generated
abelian groups. This argument applies to any $\D$-action on a finite
CW complex.
\end{proof}

\paragraph{Why density does not suffice.}
Every element of a continuous circle action is homotopic to the
identity. Here no nonzero rational class acts by a map homotopic to the
identity. For any fixed Riemannian metric on $M$, a map uniformly closer
to the identity than the injectivity radius is homotopic to it along
short geodesics. Thus $T_{1/k!}$ stays uniformly separated from the
identity as $k\to\infty$, even though $1/k!\to0$ in the usual circle.
This prevents continuous extension of this particular action.
Proposition~\ref{nocircle} excludes unrelated circle actions as well.

\clearpage
\section*{Author's disclosure of AI contributions}
I initiated this project, formulated the prompts and decided which
directions to pursue and which to defer. ChatGPT Astra (OpenAI)
supplied the mathematical construction and proof. In my public reply
\cite{RajagopalanReply2026} I referred to ChatGPT as Sam and to
Google's Gemini as Sundar. I used Gemini (Carbon and Neon) for a
separate review of the original finite cyclic argument. That review
covered the four-page proof, before the compatible-action argument
was incorporated from the addendum dated 13 December 2026.

I used ChatGPT and Codex to review the original argument and the
addendum, search the literature and public discussion, check
attributions, and draft and typeset this paper. These tools supplied
mathematical arguments as well as prose, including the explicit inverse
in Lemma~\ref{composite}. A separate Lean check covers only the abstract compatibility step under assumed lifting hypotheses. The geometric construction and full theorem have received neither formal verification
nor human peer review. I welcome corrections to the proof and references.

\par\smallskip\noindent\small The paper and its LaTeX source are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.

\small
\raggedright
\bibliographystyle{plain}
\bibliography{references}
\end{document}